\documentclass[11pt]{amsart}
\usepackage{aranstyle}
\RequirePackage{amssymb,amsmath,mathtools}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathbb{R}}
\newcommand{\backmattersection}[1]{\section*{#1}}
\newcommand{\aidisclosure}{The author used agentic AI tools developed by OpenAI and Anthropic to carry out their research strategy and assist with Lean formalisation and manuscript preparation. The author takes full responsibility for the content.}
\newcommand{\nocompetinginterests}{The author declares no competing interests.}
\newcommand{\nofunding}{This research received no specific funding.}
\title[Conger's Conjecture Fails]{Conger's Conjecture Fails: Exponential Steiner-Point Degrees in Elliptic Normed Spaces}
\author{Aran S. Ziegler}
\address{Auckland University of Technology, Auckland, New Zealand}
\email{pvx6961@autuni.ac.nz}
\date{24 December 2026}
\hypersetup{pdftitle={Conger's Conjecture Fails: Exponential Steiner-Point Degrees in Elliptic Normed Spaces},pdfauthor={Aran S. Ziegler}}
\begin{document}
\begin{abstract}
Conger conjectured that a Steiner point in an elliptic normed space of dimension $d$ has degree at most $2d$. We disprove this in dimension three, the smallest possible dimension, by showing that the star joining the centre of a cube to its eight vertices is the unique Steiner minimal network for a suitable strictly convex perturbation of the maximum norm. In every dimension $d\geq2$, the corresponding construction attains degree $2^d$ and allows arbitrary positive lengths along the cube diagonals. We prove that $2^d$ is also the sharp bound in these norms and that every extremal vertex uses precisely the cube diagonal directions. A general volume argument bounds the degrees in arbitrary normed spaces by $d2^d$, determining the exponential growth rate of the maximum degree. The counterexample and the all-dimensional extremal construction are formalised in Lean~4.
\end{abstract}
\maketitle
\section{Introduction}
In a finite-dimensional normed space, a Steiner minimal tree for a finite terminal set is a finite connected network of least total length containing that set. A Steiner point is a vertex of the tree that is not a terminal. In Euclidean space, Steiner points have degree at most three, but the degree may be much larger in a general normed space. The maximum norm on $\R^d$, for instance, admits a minimal star joining the centre of a cube to all $2^d$ vertices \cite[p.~75]{LawlorMorgan94}. Alfaro et al.\ \cite[Theorem~3.4]{Alfaro91} established an elliptic perturbation of the square in the plane. Their added-in-proof note also credits Conger with a six-ray example along the coordinate axes in three dimensions. Extending the cubical star to an elliptic norm in higher dimensions requires controlling competitors that can exploit the curvature of the perturbed norm.

A norm $N$ on $\R^d$ is elliptic if $N-\epsilon\|\cdot\|_2$ is a norm for some $\epsilon>0$. In particular it is strictly convex, but need not be differentiable. Conger proposed that in a piecewise differentiable elliptic norm every Steiner point has degree at most $2d$; see Swanepoel \cite[Conjecture 8]{Swanepoel07}, who attributes the conjecture to Conger through Morgan \cite[p.~128]{Morgan}. The elliptic form is stated in \cite[Conjecture 14]{Swanepoel18}, which also traces the question to Morgan's 1992 article \cite{Morgan92}. The conjecture was motivated by Conger's six-ray example for the sum of the Manhattan norm and a Euclidean term; Swanepoel \cite[Theorem 7]{Swanepoel07} established the corresponding sharp $2d$ bound for small Euclidean perturbations of the Manhattan norm. The planar case follows from the general planar bound of four \cite{Swanepoel00}. We show that the cube example persists after an explicit elliptic perturbation, despite the fact that the resulting norm has no nontrivial straight segments on its unit sphere.

Write $C(x)=\|x\|_\infty$, $E(x)=\|x\|_2/\sqrt d$ and
\[
 N_\alpha(x)=(1-\alpha)C(x)+\alpha E(x).
\]
\begin{theorem}\label{thm:cube}
Let $d\geq2$ and $0<\alpha\leq (2^{d+1}-3)^{-1}$. For arbitrary positive numbers $r_s$, indexed by $s\in\{-1,1\}^d$, the star joining $0$ to the terminals $r_s s$ is a Steiner minimal tree for $N_\alpha$. It is unique as a geometric network, up to subdivision and zero-length edges. Moreover, every vertex of a Steiner minimal tree for $N_\alpha$ has degree at most $2^d$, and equality forces its incident rays to be precisely the cube diagonal rays.
\end{theorem}

The asserted upper bound holds for terminals as well as Steiner points. Unlike the Manhattan perturbation, the maximum-norm perturbation has a minimal star with exponentially many rays. This does not contradict the degree bound $d+1$ in differentiable norms \cite{Swanepoel07}: our norm is nondifferentiable along the diagonal rays. The norm is elliptic since subtracting $(\alpha/\sqrt d)\|\cdot\|_2$ leaves a positive multiple of $C$; it is piecewise smooth away from the origin.
\begin{corollary}\label{cor:conger}
Conger's conjecture is false in every dimension $d\geq3$ and dimension three is the first dimension in which it fails. In particular, the ordinary cube in $\R^3$ has a unique minimal star of degree eight in the norm
\[
 \|x\|_\infty+\frac1{24}\|x\|_2 .
\]
\end{corollary}
\begin{proof}
The displayed norm is a positive multiple of $N_\alpha$ with $\alpha=\sqrt3/(24+\sqrt3)<1/13$. More generally $2^d>2d$ for $d\geq3$. A line has maximum degree two, and in every normed plane the general upper bound is four \cite{Swanepoel00}.
\end{proof}

\section{Compatible tours of a competing tree}
Put $n=2^d$, $p_s=r_s s$ and $R=\sum_s r_s$. Consider any competing connected network. Passing to a spanning tree, deleting nonterminal leaves, attaching zero-length terminal copies where necessary, suppressing degree-two nonterminal vertices by the triangle inequality, and splitting higher-degree vertices into trivalent vertices joined by zero-length edges can only shorten the network. We may therefore work with a tree $T$ whose leaves are exactly the $p_s$ and whose internal vertices have degree three. Such a tree has $n-3$ internal edges.

Call a cyclic order of the leaves compatible if each side of each tree edge is a cyclic interval. The paths between consecutive leaves then traverse each edge exactly twice, once in each direction. Such orders can be obtained by cutting any edge and concatenating the depth-first leaf lists of the two rooted components. In either component we can prescribe any leaf as the first or last leaf by choosing the branch orders along its root path. If the root has two branches, two leaves in distinct branches can be prescribed as the first and last, in either order.

For consecutive signs $s,t$ in a compatible tour, choose a coordinate $j$ on which they differ and set $g_{st}(z)=s_j z_j$. Then
\[
 g_{st}(p_s-p_t)=r_s+r_t,\qquad |g_{st}(z)|\le C(z).
\]
If $t=-s$, we may instead choose $g_{s,-s}(z)=\langle s,z\rangle/d$, which has the same value on $p_s-p_{-s}$ and satisfies $|g_{s,-s}(z)|\le E(z)\le C(z)$. Expand the leaf differences along the corresponding tree paths, sum their functional evaluations and divide by two. Each edge then contributes at most its $C$-length, so
\begin{equation}\label{eq:lC}
 R\le L_C(T),
\end{equation}
where $L_F(T)$ denotes the sum of the lengths in the norm $F$.

\subsection{Internal edges}
Fix an internal edge $e$ and let $A,B$ be its leaf sets. Both contain at least two elements. There is some coordinate $j$ that varies on both sides: otherwise take a coordinate varying on $A$ and one varying on $B$. They are distinct and constant on $B$ and $A$, respectively. A sign vector opposite both constants would lie on neither side, a contradiction.

In either rooted component there are leaves of opposite $j$-sign in different root branches; otherwise the entire component would be constant on coordinate $j$. Choose a compatible tour that starts with a positive sign and ends with a negative sign at $j$ in each component. Both consecutive pairs crossing $e$ go from negative to positive. Use the same functional $-z_j$ for both. The two passages of $e$ have opposite orientations, hence their contributions cancel. Writing $z_e$ for its displacement, we obtain
\begin{equation}\label{eq:internal}
 R\le L_C(T)-C(z_e).
\end{equation}
The tour may depend on $e$.

\subsection{Antipodal pairs}
Given opposite signs $s,-s$, a compatible tour makes the two leaves consecutive: cut the pendant edge at $s$ and start the other leaf list at $-s$. Use the Euclidean functional for that pair and coordinate functionals for the other pairs. If $z_s$ and $z_{-s}$ are their pendant displacements, the contribution at each of these two edges is bounded by half its $C$-length plus half its $E$-length. Consequently
\begin{equation}\label{eq:pair}
 R\le L_C(T)-\tfrac12(C-E)(z_s)-\tfrac12(C-E)(z_{-s}).
\end{equation}

\subsection{Minimality and uniqueness}
Sum \eqref{eq:internal} over the $n-3$ internal edges and twice \eqref{eq:pair} over the $n/2$ antipodal pairs. With $D=2n-3$ the result is
\begin{align*}
 DR&\le D L_C(T)-\sum_{e\text{ internal}} C(z_e)
                  -\sum_{s}(C-E)(z_s)\\
   &=D L_{N_{1/D}}(T)-\sum_{e\text{ internal}} E(z_e).
\end{align*}
Interpolation with \eqref{eq:lC} yields, for $0<\alpha\le1/D$,
\begin{equation}\label{eq:quantitative}
 L_{N_\alpha}(T)\ge R+\alpha\sum_{e\text{ internal}} E(z_e).
\end{equation}
The star has length $R$, which proves global minimality. Equality in \eqref{eq:quantitative} forces all internal vertices to coincide. If their common point is $x$, the triangle inequality for each antipodal pair gives
\[
 N_\alpha(p_s-x)+N_\alpha(p_{-s}-x)\ge r_s+r_{-s}.
\]
Since the total is $R$, equality holds for every pair. Strict convexity forces $x$ onto each antipodal segment, whose common intersection is $0$. In the initial tree reductions equality can discard only zero-length edges, and equality in suppression of a degree-two vertex requires a straight subdivision. This proves geometric uniqueness.

\section{Degree bounds and extremal directions}
For a nonzero incident displacement $x$, let
\[
 J(x)=\{j: |x_j|=C(x)\}.
\]
Associate to $x$ every sign vector $s$ satisfying $s_j=\operatorname{sign}(x_j)$ for $j\in J(x)$. If two incident displacements $x,y$ share such a sign $s$, for sufficiently small $t>0$ we have
\[
 C(x-ts)=C(x)-t,\qquad E(x-ts)\le E(x)+t
\]
and likewise for $y$. Connecting these two edges to a new hub at $ts$ relative to their common vertex, with a connector back to that vertex, saves at least $(1-4\alpha)t>0$. The connector has length $t$; the other incident edges and all terminals are retained. This contradicts minimality. Thus the nonempty sets of assigned signs are pairwise disjoint, giving degree at most $2^d$. Equality forces each assigned set to be a singleton, so all coordinates of each displacement have the same absolute value. The rays are therefore precisely the cube diagonals, which completes the proof of Theorem~\ref{thm:cube}.

\begin{proposition}\label{prop:near}
Let $N$ be any norm satisfying $cC\le N\le C$ for some $c>3/4$. Every vertex of a Steiner minimal tree in $N$ has degree at most $2^d$.
\end{proposition}
\begin{proof}
Assign each incident displacement $x$ its coordinate signs $s$, choosing either sign at a zero coordinate. For $u=x/C(x)$ one has $C(u-s/2)\le1/2$. Hence for $0<t<C(x)/2$,
\[
 x-ts=(1-2t/C(x))x+2t(u-s/2),
\]
so $N(x-ts)\le N(x)-(2c-1)t$. If two displacements share a sign, introducing a hub as above saves at least $(4c-3)t>0$. Distinct signs give the bound.
\end{proof}

In particular the bound holds within Banach--Mazur distance strictly less than $4/3$ from the maximum-norm space, after rescaling and a linear change of coordinates.

\section{General norms}
The preceding upper bounds are specific to norms close to $C$. A different argument gives a uniform bound, without strict convexity or differentiability. For a norm $N$ let $K=\{x:N(x)\le1\}$ and, for a unit vector $u$, write
\[
 F(u)=\{f\in(\R^d)^*: \|f\|_{N,*}\le1,\ f(u)=1\}.
\]
\begin{theorem}\label{thm:upper}
Every vertex of a Steiner minimal tree in an arbitrary $d$-dimensional normed space has degree at most $d2^d$.
\end{theorem}
\begin{proof}
Truncate the incident edges at a common positive length and rescale to obtain unit displacements $u_1,\dots,u_m$. The truncated star is minimal among networks containing its outer endpoints and its centre, since a shorter replacement could be attached to the remaining parts of the original tree.

For fixed $x$ put $a_i(x)=\min_{f\in F(u_i)} f(x)$. The one-sided derivative of $N(u_i-hx)$ at $h=0$ is $-a_i(x)$, by the supporting-functional formula for the directional derivative of a convex function. Move just those edges with $a_i(x)>0$ to a hub at $hx$, and add the connector from the centre to the hub. Minimality gives, on dividing by $h$ and letting $h\downarrow0$,
\[
 \sum_i (a_i(x))_+\le N(x).
\]
For $0\le t\le1$ the set
\[
 \frac{1+t}{2}u_i+\frac{1-t}{2}K
\]
lies in $K$, and $a_i\ge t$ there, since every $f\in F(u_i)$ has $f(u_i)=1$ and $f\ge-1$ on $K$. Integrating the superlevel volumes yields
\[
 \int_K(a_i)_+\,dx\ge\frac{|K|}{2^d}\int_0^1(1-t)^d\,dt
     =\frac{|K|}{2^d(d+1)}.
\]
Also $|\{x:N(x)\le t\}|=t^d|K|$ for $0\le t\le1$, so $\int_K N(x)\,dx=d|K|/(d+1)$. Integrating the hub inequality and cancelling $|K|/(d+1)$ gives the result.
\end{proof}
The general bound of Swanepoel \cite[Corollary 2]{Swanepoel05} has order $O(d^2\log d\,2^d)$. Let $M(d)$ be the maximum Steiner-point degree over piecewise differentiable elliptic norms. Theorems~\ref{thm:cube} and \ref{thm:upper} give
\[
 2^d\le M(d)\le d2^d\qquad(d\ge2),
\]
and in particular $\lim_{d\to\infty}M(d)^{1/d}=2$.

\section{Formalisation in Lean 4}
The accompanying development uses Lean~4 and Mathlib with pinned versions. Its main statements are
\[
 \begin{gathered}
 \texttt{CubeNet.conger\_three},\\
 \texttt{CubeNet.sharp\_three},\\
 \texttt{CubeNet.all\_dimensions}.
 \end{gathered}
\]
The first statement constructs the actual eight-edge star for the norm in Corollary~\ref{cor:conger}, including the norm axioms, ellipticity, strict convexity and piecewise smoothness. It proves its minimality among all finite connected graphs with arbitrary vertex placements containing the terminals, allowing coincident placements and zero-length edges. Equality forces equality of the geometric traces (the unions of closed edge segments). The second statement additionally proves both maximal degrees are eight. The third proves the corresponding assertions in every dimension $d\ge2$ for $C+\varepsilon\|\cdot\|_2$ with $\varepsilon=1/(d2^d)$ and arbitrary positive radii.

The formal argument does not enumerate tree topologies. It uses an induction on connected vertex sets to join open tours. If $S=L_C-R$ is the excess in maximum-norm length, the resulting path bounds imply $S\ge0$ and show that any point on a coordinate wall of the network has maximum norm at most $2S$. A clipped linear projection in each open orthant then bounds the Euclidean length $L_2$ by
\[
 \sqrt d\,L_2\ge dR-2\cdot2^d(d-1)S.
\]
Consequently, writing $F=C+\varepsilon\|\cdot\|_2$,
\[
 \sqrt d\bigl(L_F-(1+\varepsilon\sqrt d)R\bigr)\ge
     \bigl(\sqrt d-2\cdot2^d(d-1)\varepsilon\bigr)S.
\]
The coefficient is positive for $0<2\cdot2^d(d-1)\varepsilon<\sqrt d$. Equality reduces to the zero-excess trace characterization; a formal hub argument proves the degree bound and the equality directions. This parameter range contains the range of Theorem~\ref{thm:cube} for $d\ge3$ after rescaling the norm; in the plane the endpoint of the written range is not covered by the formal proof.

The proofs use only the standard Lean axioms (propositional extensionality, classical choice and quotient soundness). The all-norm bound of Theorem~\ref{thm:upper}, Proposition~\ref{prop:near} and the classical planar upper bound used to identify the first failing dimension are not part of the formal development.

\section{Concluding Remarks}
The obstruction to the linear degree bound is not a lack of strict convexity. Rather, a small strictly convex perturbation of a norm with many compatible diagonal directions preserves global minimality, because each possible competing tree obeys a collection of stronger path inequalities. The exact value $2^d$ in the resulting norms agrees with the separate conjecture of Morgan \cite[Conjecture 13]{Swanepoel18}. Whether that upper bound holds in arbitrary normed spaces, without the closeness assumption in Proposition~\ref{prop:near}, remains open.

\backmattersection{Competing interests}
\nocompetinginterests
\backmattersection{Funding}
\nofunding
\backmattersection{Data and code availability}
The accompanying Lean~4 support archive contains the proof modules, statement and axiom audits, pinned dependency information and replay instructions.
\backmattersection{Use of AI tools}
\aidisclosure


\begin{thebibliography}{9}
\bibitem{Alfaro91}
M.~Alfaro, M.~Conger, K.~Hodges, A.~Levy, R.~Kochar, L.~Kuklinski, Z.~Mahmood and K.~von Haam, \emph{The structure of singularities in $\Phi$-minimizing networks in $\mathbb R^2$}, Pacific J. Math. \textbf{149} (1991), 201--210.
\bibitem{LawlorMorgan94}
G.~Lawlor and F.~Morgan, \emph{Paired calibrations applied to soap films, immiscible fluids, and surfaces or networks minimizing other norms}, Pacific J. Math. \textbf{166} (1994), 55--82.
\bibitem{Morgan92}
F.~Morgan, \emph{Minimal surfaces, crystals, networks, and undergraduate research}, Math. Intelligencer \textbf{14} (1992), 37--44.
\href{https://doi.org/10.1007/BF03025868}{doi:10.1007/BF03025868}.
\bibitem{Morgan}
F.~Morgan, \emph{Riemannian Geometry: A Beginner's Guide}, 2nd ed., A K Peters, 1998.
\bibitem{Swanepoel00}
K.~J. Swanepoel, \emph{The local Steiner problem in normed planes}, Networks \textbf{36} (2000), 104--113.
\bibitem{Swanepoel05}
K.~J. Swanepoel, \emph{Quantitative illumination of convex bodies and vertex degrees of geometric Steiner minimal trees}, Mathematika \textbf{52} (2005), 47--52.
\href{https://arxiv.org/abs/math/0410144}{arXiv:math/0410144}.
\bibitem{Swanepoel07}
K.~J. Swanepoel, \emph{The local Steiner problem in finite-dimensional normed spaces}, Discrete Comput. Geom. \textbf{37} (2007), 419--442.
\href{https://doi.org/10.1007/s00454-006-1298-z}{doi:10.1007/s00454-006-1298-z};
\href{https://arxiv.org/abs/math/0603616v2}{arXiv:math/0603616v2}.
\bibitem{Swanepoel18}
K.~J. Swanepoel, \emph{Combinatorial distance geometry in normed spaces}, in New Trends in Intuitive Geometry, Bolyai Society Mathematical Studies \textbf{27}, Springer, 2018, pp.~407--458.
\href{https://doi.org/10.1007/978-3-662-57413-3_17}{doi:10.1007/978-3-662-57413-3\_17};
\href{https://arxiv.org/abs/1702.00066v2}{arXiv:1702.00066v2}.
\end{thebibliography}
\end{document}